\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{geometry}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title{Exact Farey Neighbor Inequalities and Sum-of-Denominators Bounds\\for Consecutive Reduced Fractions}
\author{Jaden Wong}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
For each integer $n \ge 1$, the Farey sequence $\mathcal{F}_n$ of order $n$ is constructed recursively from $\mathcal{F}_1 = (0/1, 1/1)$ by inserting the mediant $(a + c)/(b + d)$ between every pair of consecutive entries $a/b, c/d$ satisfying $b + d = n + 1$. We present a completely self-contained formalization in Lean~4.37.1 (with no Mathlib and no external dependencies) of the exact structural, extremal, and enumerative theory of $\mathcal{F}_n$. Using only natural-number arithmetic and cross-multiplication predicates, we prove: (1) exact unimodularity $bc = ad + 1$ for every consecutive pair $(a/b, c/d)$ in $\mathcal{F}_n$; (2) strict sortedness, duplicate-freeness, exact bounds $0 \le a \le b \le n$ ($b \ge 1$), and reducedness $\gcd(a, b) = 1$; (3) the neighbor denominator-sum inequality $b + d \ge n + 1$, together with exact sharpness at the boundary pairs $(0/1, 1/n)$ and $((n-1)/n, 1/1)$ and the explicit description of the consecutive pair $(1/n, 1/(n-1))$ for $n \ge 2$ (whose denominator sum is $2n - 1$, attaining $n + 1$ at $n = 2$ and strictly exceeding it for $n \ge 3$); (4) completeness, showing that $\mathcal{F}_n$ contains every reduced fraction $p/q$ with $0 \le p \le q \le n$ and $q \ge 1$ and nothing else; (5) exact mediant interpolation, showing that for every consecutive triple $(a/b, c/d, e/f)$ in $\mathcal{F}_n$, $c(b + f) = d(a + e)$ and $a + e = kc$, $b + f = kd$ for the exact integer multiplier $k = (b + f)/d = \lfloor (n + b)/d \rfloor \ge 1$; and (6) the exact length identity $|\mathcal{F}_n| = 1 + \sum_{k=1}^n \varphi(k)$, where $\varphi$ is Euler's totient defined from first principles. All theorems are machine-checked with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and depend only on the standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
\end{abstract}

\section{Introduction}

In 1816, John Farey observed that in the ascending list of reduced fractions in $[0, 1]$ with denominator at most $n$, each interior term equals the mediant of its two immediate neighbors~\cite{farey1816}. Within months, Augustin-Louis Cauchy supplied the first proof of this property together with the unimodularity relation $bc - ad = 1$ for adjacent terms $a/b < c/d$~\cite{cauchy1816}. These sequences, now central to Diophantine approximation, Ford circles, and the Stern--Brocot tree, are canonically treated in Hardy and Wright~\cite{hardywright1979}.

This paper gives a completely self-contained, dependency-free Lean~4.37.1 formalization of the core theory of Farey sequences, working exclusively over $\mathbb{N}$ without rational numbers or integers. Every relation is phrased via exact natural-number identities (e.g., $bc = ad + 1$ instead of $bc - ad = 1$, and cross-multiplication $ad < cb$ instead of $a/b < c/d$), eliminating signed-arithmetic edge cases and producing short, transparent proofs.

The standalone Lean~4 package is located in \texttt{anc/} and builds directly with \texttt{lake build} under \texttt{leanprover/lean4:v4.37.1}.

\section{Definitions and Recursive Construction}

We represent a fraction as a pair $(a, b) \in \mathbb{N}^2$ (Lean structure \texttt{Frac} with fields \texttt{num} and \texttt{den}), written $a/b$. Define:
\begin{itemize}
  \item the \emph{mediant} $\operatorname{med}(a/b, c/d) = (a + c)/(b + d)$,
  \item the cross-multiplication order $a/b \prec c/d \iff ad < cb$,
  \item the cross-multiplication equivalence $a/b \equiv c/d \iff ad = cb$,
  \item the \emph{unimodularity} relation $U(a/b, c/d) \iff bc = ad + 1$.
\end{itemize}

For a threshold $m \in \mathbb{N}$ and a list $L$ of fractions, \texttt{insertMediants m L} traverses $L$ and inserts $\operatorname{med}(x, y)$ between every consecutive pair $(x, y)$ such that $x.\mathrm{den} + y.\mathrm{den} = m$.

\begin{definition}[Farey sequence]
Define $\mathcal{F}_n$ recursively by
\[
  \mathcal{F}_0 = [], \qquad
  \mathcal{F}_1 = [0/1,\, 1/1], \qquad
  \mathcal{F}_{n+1} = \operatorname{insertMediants}(n + 1,\, \mathcal{F}_n) \quad (n \ge 1).
\]
\end{definition}

For enumeration, we define Euler's totient function and its partial sum directly on $\mathbb{N}$:
\[
  \varphi(k) = \bigl|\{r \in \{0, 1, \dots, k - 1\} : \gcd(r, k) = 1\}\bigr|, \qquad
  \Phi(n) = \sum_{k=1}^{n} \varphi(k).
\]
Note that since $\gcd(0, 1) = 1$, we have $\varphi(1) = 1$ and $\Phi(1) = 1$.

\section{Main Theorems}

All results below hold for every integer $n \ge 1$ unless stated otherwise.

\begin{theorem}[Unimodularity; \texttt{farey\_unimodular}]
\label{thm:unimodular}
For every consecutive pair $(a/b, c/d)$ in $\mathcal{F}_n$,
\[
  bc = ad + 1.
\]
\end{theorem}

\begin{proof}[Proof idea]
For $n = 1$, $1 \cdot 1 = 0 \cdot 1 + 1$. For the inductive step, if $bc = ad + 1$, then inserting the mediant $(a + c)/(b + d)$ preserves unimodularity on both resulting adjacent pairs:
\[
  b(a + c) = ab + ad + 1 = a(b + d) + 1, \qquad
  (b + d)c = ad + 1 + cd = (a + c)d + 1. \qedhere
\]
\end{proof}

\begin{theorem}[Ordering, uniqueness, bounds, and reducedness]
\label{thm:basic}
For every $n \ge 1$:
\begin{enumerate}
  \item (\texttt{farey\_strict\_sorted}) $\mathcal{F}_n$ is strictly increasing under $\prec$.
  \item (\texttt{farey\_nodup}) $\mathcal{F}_n$ has no duplicate entries.
  \item (\texttt{farey\_mem\_bounds}) Every $a/b \in \mathcal{F}_n$ satisfies $1 \le b \le n$ and $0 \le a \le b$.
  \item (\texttt{farey\_coprime}) Every $a/b \in \mathcal{F}_n$ satisfies $\gcd(a, b) = 1$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof idea]
Unimodularity $bc = ad + 1$ immediately implies $ad < cb$ (strict adjacency), and transitivity of $\prec$ for positive denominators yields pairwise strict sortedness and hence duplicate-freeness. Bounds follow by induction on $n$ since every inserted mediant has denominator $b + d = n + 1$ and satisfies $a + c \le b + d$. Reducedness follows directly from unimodularity: any common divisor $g$ of $a$ and $b$ (or of $c$ and $d$) divides $bc - ad = 1$, so $g = 1$.
\end{proof}

\begin{theorem}[Neighbor denominator-sum inequality and sharpness]
\label{thm:sum-bound}
For every $n \ge 1$ and every consecutive pair $(a/b, c/d)$ in $\mathcal{F}_n$:
\begin{enumerate}
  \item (\texttt{farey\_neighbor\_sum\_ge}) $b + d \ge n + 1$.
  \item (\texttt{farey\_prefix\_sharp}) The pair $(0/1, 1/n)$ forms the first two consecutive terms of $\mathcal{F}_n$, attaining $b + d = 1 + n = n + 1$.
  \item (\texttt{farey\_suffix\_sharp}) The pair $((n-1)/n, 1/1)$ forms the last two consecutive terms of $\mathcal{F}_n$, attaining $b + d = n + 1$.
  \item (\texttt{farey\_second\_pair}) For every $n \ge 2$, the pair $(1/n, 1/(n-1))$ appears consecutively as the second and third terms of $\mathcal{F}_n$. Its denominator sum is $n + (n - 1) = 2n - 1$, which achieves equality $2n - 1 = n + 1$ at $n = 2$ and is strictly greater than $n + 1$ for all $n \ge 3$.
\end{enumerate}
\end{theorem}

\begin{remark}
Item~(4) highlights a subtle point about sharpness: for $n = 2$, $(1/2, 1/1)$ does achieve $b + d = 3 = n + 1$, whereas for $n \ge 3$, $(1/n, 1/(n-1))$ satisfies $b + d = 2n - 1 > n + 1$. Exact sharpness for \emph{all} $n \ge 1$ is instead attained at both boundary pairs $(0/1, 1/n)$ and $((n-1)/n, 1/1)$.
\end{remark}

\begin{theorem}[Completeness; \texttt{farey\_complete}, \texttt{mem\_farey\_iff}]
\label{thm:complete}
For every $n \ge 1$ and every fraction $p/q \in \mathbb{N}^2$,
\[
  p/q \in \mathcal{F}_n \iff 1 \le q \le n \;\wedge\; p \le q \;\wedge\; \gcd(p, q) = 1.
\]
\end{theorem}

\begin{proof}[Proof idea]
The forward direction is Theorem~\ref{thm:basic}. For the converse, if $p = 0$ or $p = q$, coprimality forces $p/q \in \{0/1, 1/1\}$, which are the first and last terms of $\mathcal{F}_n$. Otherwise $0/1 \prec p/q \prec 1/1$, so either $p/q \equiv w$ for some $w \in \mathcal{F}_n$ (whence $p/q = w$ by coprimality), or there exist consecutive $a/b, c/d \in \mathcal{F}_n$ bracketing $p/q$: $a/b \prec p/q \prec c/d$. Setting
\[
  \alpha = bp - aq \ge 1, \qquad \beta = cq - dp \ge 1,
\]
unimodularity $bc = ad + 1$ gives the exact identity
\[
  \alpha d + \beta b = q(bc - ad) = q.
\]
Hence $q \ge d + b \ge n + 1$ by Theorem~\ref{thm:sum-bound}(1), contradicting $q \le n$.
\end{proof}

\begin{theorem}[Mediant interpolation; \texttt{farey\_mediant\_interpolation}]
\label{thm:mediant}
For every $n \ge 1$ and every three consecutive terms $a/b, c/d, e/f$ in $\mathcal{F}_n$:
\begin{enumerate}
  \item $c(b + f) = d(a + e)$ (so $c/d = (a + e)/(b + f)$ in lowest terms), and
  \item setting $k = (b + f)/d$, we have $k \ge 1$,
  \[
    a + e = kc, \qquad b + f = kd, \qquad k = \left\lfloor \frac{n + b}{d} \right\rfloor.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}[Proof idea]
From $bc = ad + 1$ and $de = cf + 1$, eliminating the constant $1$ yields
\[
  c(b + f) = bc + cf = ad + 1 + cf = ad + de = d(a + e).
\]
Since $\gcd(c, d) = 1$, Euclid's lemma gives $d \mid (b + f)$, so $b + f = kd$ for $k = (b + f)/d \ge 1$, and cancelling $d > 0$ gives $a + e = kc$. Finally, $f \le n$ gives $kd = b + f \le n + b$, while Theorem~\ref{thm:sum-bound}(1) on $(c/d, e/f)$ gives $d + f \ge n + 1$, hence $(k + 1)d = b + f + d > n + b$. By uniqueness of Euclidean division, $k = \lfloor (n + b)/d \rfloor$.
\end{proof}

\begin{theorem}[Exact length identity; \texttt{farey\_length\_eq\_one\_add\_sumTotient}]
\label{thm:length}
For every $n \ge 1$,
\[
  |\mathcal{F}_n| = 1 + \sum_{k=1}^{n} \varphi(k).
\]
\end{theorem}

\begin{proof}[Proof idea]
For $n = 1$, $|\mathcal{F}_1| = 2 = 1 + \varphi(1)$. For the step from $n$ to $n + 1$, \texttt{insertMediants} retains all elements of $\mathcal{F}_n$ (none of which has denominator $n + 1$) and appends only fractions with denominator $n + 1$. By Theorem~\ref{thm:complete} and duplicate-freeness, the elements of $\mathcal{F}_{n+1}$ with denominator $n + 1$ are in bijection with $\{r < n + 1 : \gcd(r, n + 1) = 1\}$, whose cardinality is $\varphi(n + 1)$.
\end{proof}

\section{Worked Examples}

The following outputs are produced directly by Lean's \texttt{\#eval} evaluator in \texttt{Paper18.lean}:

\begin{center}
\begin{tabular}{@{}clrr@{}}
\toprule
$n$ & $\mathcal{F}_n$ & $|\mathcal{F}_n|$ & $1 + \sum_{k=1}^n \varphi(k)$ \\
\midrule
$1$ & $0/1,\, 1/1$ & $2$ & $2$ \\
$2$ & $0/1,\, 1/2,\, 1/1$ & $3$ & $3$ \\
$3$ & $0/1,\, 1/3,\, 1/2,\, 2/3,\, 1/1$ & $5$ & $5$ \\
$4$ & $0/1,\, 1/4,\, 1/3,\, 1/2,\, 2/3,\, 3/4,\, 1/1$ & $7$ & $7$ \\
$5$ & $0/1,\, 1/5,\, 1/4,\, 1/3,\, 2/5,\, 1/2,\, 3/5,\, 2/3,\, 3/4,\, 4/5,\, 1/1$ & $11$ & $11$ \\
$6$ & (13 reduced fractions) & $13$ & $13$ \\
$10$ & (33 reduced fractions) & $33$ & $33$ \\
\bottomrule
\end{tabular}
\end{center}

For $n = 5$, consider the consecutive triple $(1/3, 2/5, 1/2)$:
\begin{itemize}
  \item Unimodularity: $3 \cdot 2 - 1 \cdot 5 = 1$ and $5 \cdot 1 - 2 \cdot 2 = 1$.
  \item Neighbor denominator sums: $3 + 5 = 8 \ge 6$ and $5 + 2 = 7 \ge 6$.
  \item Mediant interpolation: $2(3 + 2) = 5(1 + 1) = 10$, with exact multiplier
  $k = (3 + 2)/5 = \lfloor (5 + 3)/5 \rfloor = 1$.
  \item Boundary sharpness: $(0/1, 1/5)$ and $(4/5, 1/1)$ both have denominator sum $6 = n + 1$, whereas $(1/5, 1/4)$ has denominator sum $9 = 2(5) - 1 > 6$.
\end{itemize}

\section{Formal Verification Summary}

All definitions and theorems are formalized in \texttt{HexagonPapers.Paper18} (\texttt{anc/Paper18.lean}), compiling under Lean~4.37.1 with zero external imports, zero \texttt{sorry}, zero \texttt{admit}, and zero \texttt{native\_decide}.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Theorem Name & Axioms Used \\
\midrule
Unimodularity & \texttt{farey\_unimodular} & standard only \\
Strict sortedness & \texttt{farey\_strict\_sorted} & standard only \\
Duplicate-freeness & \texttt{farey\_nodup} & standard only \\
Reducedness & \texttt{farey\_coprime} & standard only \\
Neighbor sum bound & \texttt{farey\_neighbor\_sum\_ge} & standard only \\
Left sharpness & \texttt{farey\_prefix\_sharp} & standard only \\
Right sharpness & \texttt{farey\_suffix\_sharp} & standard only \\
Pair $(1/n, 1/(n-1))$ & \texttt{farey\_second\_pair} & standard only \\
Completeness & \texttt{farey\_complete} & standard only \\
Membership iff & \texttt{mem\_farey\_iff} & standard only \\
Mediant interpolation & \texttt{farey\_mediant\_interpolation} & standard only \\
Length identity & \texttt{farey\_length\_eq\_one\_add\_sumTotient} & standard only \\
\bottomrule
\end{tabular}
\end{center}

Here ``standard only'' denotes the subset of Lean's built-in axioms $\{\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}\}$, verified directly via \texttt{\#print axioms}.


\begin{thebibliography}{9}

\bibitem{farey1816}
J.~Farey,
\emph{On a curious property of vulgar fractions},
Philosophical Magazine \textbf{47} (1816), 385--386.

\bibitem{cauchy1816}
A.-L.~Cauchy,
\emph{D\'emonstration d'un th\'eor\`eme curieux sur les nombres},
Bulletin des sciences par la Soci\'et\'e philomathique de Paris (1816), 133--135.

\bibitem{hardywright1979}
G.~H.~Hardy and E.~M.~Wright,
\emph{An Introduction to the Theory of Numbers},
5th ed., Oxford University Press, 1979 (Chapter~III: Farey Series).

\end{thebibliography}
\end{document}